\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.89in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A Disproof of John Nash's Equilibrium Claim in the Three-Player Agencies Model},pdfauthor={C. M. Hong},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Nash's three-player agencies model]{A Disproof of John Nash's Equilibrium Claim\\ in the Three-Player Agencies Model}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026}
\subjclass[2020]{Primary 91A10, Secondary 91A12, 91A40}
\keywords{John Nash, agencies method, coalition formation, Nash equilibrium, bargaining, Lean}
\IfFileExists{Nash_Three_Player_Agencies_Model_Lean.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Nash_Three_Player_Agencies_Model_Lean.zip} >>} file {Nash_Three_Player_Agencies_Model_Lean.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Nash_Three_Player_Agencies_Model_Lean.zip) /UF (Nash_Three_Player_Agencies_Model_Lean.zip) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(Nash_Three_Player_Agencies_Model_Lean.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The Lean archive is embedded in this PDF and is also available as a separate ZIP file.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\begin{document}
\begin{abstract}
John Nash's 2008 three-player agencies model has no local pure-strategy equilibrium. With finite demands, positive termination probabilities and pair values in $[0,1]$, every feasible profile admits arbitrarily small, strictly profitable unilateral deviations. At the allocations in Nash's Figures~5 and~6, each player can gain in any one contest while holding the elector's receipt fixed. Interior stationary points are saddles. The largest gains we found numerically at the two reconstructed profiles were below $10^{-7}$ of the deviator's payoff. With closed interval constraints on demands, any local equilibrium must have a binding constraint. The unconstrained result extends to heterogeneous voting responses and unequal failure payments. Lean~4 verifies both nonexistence theorems, the single-contest result and the constraint corollary.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\section{The question}
Nash \cite[pp.~552, 554]{N} calls the results of his three-player calculations “equilibrium solutions”. In 2012 Nash, Nagel, Ockenfels and Selten wrote that “the robots employed optimal strategies, being the computational result of complex systems of equations” \cite[p.~20358]{experiment}. We test optimality directly. Nash did not claim that first-order conditions generally suffice.

\begin{theorem}\label{main}
Let $e_3>0$, $0<e_4,e_5\le1$ and $0\le b_{ij}\le1$ for every pair. In the three-player game specified below, every feasible profile admits arbitrarily small, strictly profitable unilateral deviations by one player. This includes both parameter sets in Figures~5 and~6 of \cite{N}.
\end{theorem}

A pure strategy lies in $\mathbb R\times(\mathbb R\times\Delta^2)^4$. There is one first demand and, in four later contests, a demand and three nonnegative shares summing to one. This gives thirteen free coordinates. Nash bounds shares \cite[p.~550]{N} and specifies no demand bounds in the equations. We use finite real demands and allow unilateral changes even at symmetric profiles. The objective is the raw receipt $PP_i$ \cite[p.~552]{N}. Nash normalizes the payoffs for display in Figures~5 and~6.

\subhead{Elections}
Votes are independent within a trial. Among votes cast, one is chosen uniformly. An empty election repeats unless it terminates, with conditional probability $e_4$ in the first round and $e_5$ in the second. Termination without a first vote pays zero. If $F$ elects $L$, the second election is between $L$ and the remaining player $S$. Termination without a second vote pays $b_{FL}/2$ each to $F,L$ and zero to $S$.

An offer $u$ to a contestant with demand $d$ gives odds $\exp((u-d)/e_3)$ of voting for the opponent against abstention. If $F$ elects $L$, only $L,S$ control that second election. Thus $F$'s conditional receipt $q_{FL}$ is determined before the first vote probabilities are computed. On one trial,
\[
 a_{FL}=\exp((q_{FL}-d_F)/e_3),\qquad
 \Pr(F\text{ votes for }L)=\frac{a_{FL}}{1+a_{FL}+a_{FS}}.
\]

\subhead{Why equilibrium fails}
With three positive shares, a contestant can change the two offers and the demand to gain while holding the elector's receipt fixed. Even a stationary point is a strict saddle on this surface. This settles Nash's two examples. At the allocation boundary, indifference over the first demand imposes incompatible tests across players.

\newpage
\section{A profitable change in one contest}
Fix a branch in which elector $F$ chooses a representative. The winner of the second election divides one unit among all three players. Take either contestant $i$, the representative or the remaining player. Write $q,T$ for the conditional expected receipts of $F,i$ in this branch. A change confined to $i$'s choices here that preserves $q$ leaves all first votes unchanged. The branch is reached with positive probability, so any increase in $T$ raises $i$'s overall payoff.
Let $y$ be the probability that $i$ votes for the opponent and $x$ the probability that the opponent votes for $i$. Write $f=e_5$ and put
\[
 A=x(1-y/2),\quad B=y(1-x/2),\quad H=f(1-x)(1-y),\quad E=A+B+H.
\]
For receipts $\alpha,\beta,\rho$ when $i$ wins, the opponent wins, or the election terminates without a vote, the expected receipt is
\begin{equation}\label{val}
 V=\frac{A\alpha+B\beta+H\rho}{E}.
\end{equation}

\begin{lemma}\label{solo}
If a contestant assigns three positive shares on winning, that contestant has arbitrarily small, strictly profitable deviations in this contest alone, keeping $q$ fixed. This holds for either role.
\end{lemma}
\begin{proof}
Suppose no such deviations exist. Write $u,v,1-u-v$ for $i$'s offers to the opponent, $F$ and self, respectively. Let the opponent give $s$ to $F$ and keep $R$. On failure let $F$ receive $\rho$ and $i$ receive $\tau$. Vary $x,y$ near their initial values by adjusting $u$ and $i$'s demand, and hold $q$ fixed by setting
\[
 u(x)=d_{\rm opp}+e_3\log(x/(1-x)),\qquad
 v=(Eq-Bs-H\rho)/A.
\]
If the opponent offers $t$ to $i$, set $i$'s demand to $t-e_3\log(y/(1-y))$. These choices recover the initial move at the initial $x,y$. Continuity and positive shares preserve feasibility. Since the branch has positive probability, $1-q-T$ must have a local minimum $c$. Set $U=u-c$, $k_0=f(1-\rho-\tau-c)$ and $j_0=R-c$. Then $G=E(1-q-T-c)$ is nonnegative nearby and vanishes at the initial point. To see the role of the failure payments, subtract the receipts of $F$ and $i$ from one in each outcome. The remainders are $u,R,1-\rho-\tau$, so
\[
 G=A(u-c)+B(R-c)+H(1-\rho-\tau-c).
\]
In particular $\tau$ enters only through the constant $k_0$. The function $G$ is affine in $y$ with endpoint functions
\[
 G_0=xU+(1-x)k_0,\qquad G_1=(x/2)U+(1-x/2)j_0.
\]
At the initial $x$, affinity and the interior zero force $G$ to vanish for every nearby $y$. For each of these $y$ the $x$-derivative vanishes as well. Thus $G_0,G_1,G'_0,G'_1$ all vanish at that $x$. Combining $G_0+(1-x)G'_0$ and $G_1+(2-x)G'_1$ gives two incompatible identities
\[
 U=-x(1-x)u',\qquad U=-x(1-x/2)u',
\]
since $x>0$ and $u'>0$.
\end{proof}

\subhead{Application to Nash's figures}
All the offers in Figures~5 and~6 of \cite[pp.~547--548]{N} lie strictly between $.27$ and $.37$. The winner therefore keeps more than $.26$. Each player can gain in \emph{any one} of their four contests, with the other three contests and the first demand fixed. This conclusion holds for every feasible profile with offers in those intervals, independently of rounding or stationarity. Section~6 examines the sizes of particular gains.

\subhead{What remains}
At a local equilibrium every winning division would have to give someone zero. We now show that the first election rules out even these boundary profiles.

\newpage
\section{The first election}
Fix a player $i$. Write $h,a,b>0$ for the total odds of voting against abstention for $i,F,J$ respectively. For instance, $F$ votes with probability $a/(1+a)$. Let $r$ be $i$'s mean payoff conditional on selection of $i$'s vote. Write $Y,Z$ for the analogous conditional means for $F,J$ multiplied by $a,b$ respectively. These means include the second election. Set
\[
 C(b)=1+b/2,\quad D(b)=1/2+b/3,\quad W=1+(a+b)/2+ab/3.
\]
Enumerating the seven nonempty sets of voters and accounting for retries gives $i$'s payoff
\begin{equation}\label{pay}
 \frac{N+hL}{K+hM},\quad
 \begin{aligned}
 N&=C(b)Y+C(a)Z,& K&=e_4+a+b+ab,\\
 L&=Wr+D(b)Y+D(a)Z,& M&=(1+a)(1+b).
 \end{aligned}
\end{equation}
For example, when both $F,J$ vote and $i$ abstains, the contribution to $N$ is $(bY+aZ)/2$. The probability of returning to the same trial is $(1-e_4)/[(1+h)(1+a)(1+b)]$. Multiplying the expected-payoff recursion by $(1+h)(1+a)(1+b)$ and collecting the retry term yields \eqref{pay}. The denominator is $(1+h)(1+a)(1+b)-(1-e_4)$.

For the rest of the proof suppose there is a local equilibrium. No player gains by a feasible change in some neighborhood of their own thirteen coordinates. Write $p$ for $i$'s payoff. Changing only the first demand $d$ to $d-e_3\log(h'/h)$ realizes any nearby $h'>0$ without changing the coefficients. The affine function $N-pK+h'(L-pM)$ is nonpositive nearby and zero at $h$. Hence
\begin{equation}\label{flat}
 N=pK,\qquad L=pM.
\end{equation}
Moreover $p>0$. In one contest multiply both gifts by a factor just below one, leaving a positive residual. Finite demands give strictly positive probabilities of reaching and winning that contest. All other receipts are nonnegative. Hence $r>0$ as well. If $r=0$, then $N>0$ gives $L<N$ by $D<C$, whereas $M\ge K$.

\subhead{Changing a single branch}
Consider $i$ as a contestant in one branch selected by $F$'s vote. Let $q,T$ be the receipts there of $F,i$, and $g(q)$ the odds of this vote against abstention. Varying the contest replaces $g(q)$ in $a$ and $g(q)T$ in $Y$, keeping $r,b,Z$ fixed. Choose a product neighborhood on which no unilateral change improves the payoff. At the original first odds $h$ and at any distinct nearby $h'$, the unchanged contest choices still yield $p$ by \eqref{flat}. The original contest must therefore locally maximize
\begin{equation}\label{scores}
 S_0+h'S_1,\qquad S_0=g(q)[C(b)T+k],\quad S_1=g(q)[D(b)T+j],
\end{equation}
where
\[
 k=Z/2-(1+b)p,\qquad j=Z/3+D(b)r-(1+b)p.
\]
Indeed, substitute $a=a_0+g(q)$ and $Y=Y_0+g(q)T$ into $N-pK+h'(L-pM)$ and keep the terms depending on the contest. This accounts for the change in $F$'s voting probabilities. On a two-sided smooth path, the two derivative equations imply $S_0'=S_1'=0$. At a boundary we use the combined score directly.

Both constants are negative. For $k$, use $C(a)Z\le pK\le p(1+a)(1+b)$ and $1+a<2C(a)$. For $j$, expand $L=pM$ to obtain
\[
 (1+a)j=-[C(b)-D(b)]r-D(b)Y-Z/6<0.
\]

\newpage
\section{The allocation boundary}

Draw an arrow $i\to F$ precisely when
\begin{equation}\label{arrow}
 C(b)j-D(b)k=C(b)D(b)(r-p)+(Z-bp)/12=0.
\end{equation}
This condition depends on the identity of $F$, but is the same for either representative $F$ might elect.

\begin{lemma}\label{one}
Each player has at most one outgoing arrow. If $i\to F$ is absent, changing only $i$'s second demand in either branch of $F$ leaves both $q$ and $T$ constant.
\end{lemma}
\begin{proof}
If both arrows leave $i$, \eqref{arrow} and its counterpart with $(a,Y)$ exchanged with $(b,Z)$ give
\[
 Y-ap=-12C(a)D(a)(r-p),\quad Z-bp=-12C(b)D(b)(r-p).
\]
Inserting these in $L-pM=0$ gives
\[
 [W-12D(a)D(b)(C(a)+C(b))](r-p)=0.
\]
The bracket is strictly negative. Indeed $12D(a)D(b)=3+2(a+b)+4ab/3>W$ and $C(a)+C(b)>2$. Thus $r=p$, $Y=ap$ and $Z=bp$. Now $N=pK$ forces $e_4p=0$, a contradiction.

For the second assertion, varying $i$'s second demand realizes every nearby $y$. By \eqref{scores} both $S_0'$ and $S_1'$ vanish. Multiplying the second by $C(b)$ and subtracting $D(b)$ times the first gives
\[
 [C(b)j-D(b)k]g'(q)q'=0.
\]
Since $g'(q)>0$, absence of the arrow implies $q'=0$, hence $T'=0$. Each payoff is a ratio of affine functions of $y$ with positive denominator. Subtracting its value at the initial point and clearing the denominator gives an affine function whose value and derivative both vanish, so it vanishes identically.
\end{proof}

For a receipt $V$ in \eqref{val} constant in $y$, evaluation at $0,1$ gives
\begin{equation}\label{ends}
 x\alpha+f(1-x)\rho=(x+f(1-x))V,\qquad
 (x/2)\alpha+(1-x/2)\beta=V.
\end{equation}
For nonnegative receipts, $\beta=0$ then forces $\alpha=\rho=V=0$, since the first equation gives $V\ge x\alpha$ and the second gives $V=x\alpha/2$. These endpoint evaluations require no infinite demand.

\subhead{Claim 1}
If $T=0$, player $i$ cannot give $F$ a positive share when $i$ wins. Transferring any sufficiently small part of that gift to $i$'s residual leaves both second votes fixed, decreases $q$ and keeps $T$ nonnegative. Taking $h'=h$ in \eqref{scores}, this strictly raises $S_0+hS_1$ because $k+hj<0$ and $g$ is strictly increasing.

\begin{lemma}\label{forced}
If $F$ elects $i$ and their pair has positive value, then $i\to F$. If the pair has zero value and $q>0$, both contestants have arrows to $F$.
\end{lemma}
\begin{proof}
Take $i$ to be the leader in the positive case and either contestant in the zero case. The opponent's failure payment is zero. Suppose the arrow is absent. By Lemma~\ref{one}, both $q,T$ satisfy \eqref{ends}. The opponent must give $F$ a positive share, since $F$ has either a positive failure payment or $q>0$. The opponent must also give $i$ a positive share. Otherwise \eqref{ends} gives $T=0$ and zero failure payment for $i$, excluding the positive case. In the zero case $i$ would give $F$ nothing by Claim 1, forcing $q=0$ by the first equation of \eqref{ends}.

Lemma~\ref{solo} now forces the opponent to keep zero when elected. Apply the linear identities \eqref{ends} to $1-q-T$ by subtracting the two sets of identities from those for the constant $1$. The resulting receipts are the share $i$ gives the opponent, zero, and the unallocated surplus on failure. All three are nonnegative, so the first is zero. Thus the opponent receives zero in every outcome, yet gives $F$ a positive share. Claim 1 applied with the contestants interchanged gives the contradiction.
\end{proof}

\newpage

\section{Proof of the theorem and extensions}
\begin{proof}[Proof of Theorem~\ref{main}]
A positive pair forces arrows in both directions by Lemma~\ref{forced}, since either member can elect the other. Two positive pairs would therefore violate Lemma~\ref{one}. If exactly one pair is positive, the third player's own vote has $r>0$, so at least one of that player's two branches has $q>0$. This forces both members of the positive pair to point also to the third player, again impossible. If all pairs have value zero, the same argument gives two incoming arrows at every player. Six arrows cannot fit within the three allowed by Lemma~\ref{one}.
\end{proof}

\begin{theorem}\label{general}
Local nonexistence persists if each first voter has a locally free positive common multiplier on two branch weights $g(q)>0$, each differentiable on $\mathbb R$ with $g'>0$. Each second contest may have its own positive logit scale and its own $0<f\le1$. A productive pair may divide any positive total at most one into two strictly positive failure payments, possibly depending on who leads. An unproductive pair pays zero in both directions. The solo player receives zero on failure.
\end{theorem}
\begin{proof}
The multiplier realizes all nearby odds while preserving $r$. In \eqref{scores} absorb the other voter's fixed multiplier into $g$. Lemma~\ref{one} uses only positivity and the derivative sign. In Lemmas~\ref{solo} and~\ref{forced} all second-election parameters are local to one contest. The final count uses only the common productivity status in both directions.
\end{proof}

\subhead{Demand constraints}
If each player faces a fixed admissible set of five demands, any local equilibrium must place some player's demand vector outside the interior of that set. Otherwise every sufficiently small deviation in Theorem~\ref{main} remains feasible. With closed interval constraints at least one demand must bind. This is a necessary condition only.

\subhead{Scope}
Weights $g(q)=\exp(q)+c$, $c>0$, qualify. Nash's later proposal \cite{update} allows separate first demands for the two nominees and responses to their voting probabilities. The common multiplier argument does not cover that proposal. Lotteries over strategy vectors, exact zero or unit vote probabilities, and zero termination rates also remain outside our result. Lemma~\ref{solo} alone needs no first-demand variation.

\subhead{Related work}
Patty \cite{patty} studies local equilibrium in probabilistic voting. Here a single demand affects two possible nominations, with vote weights determined by subsequent contests. Okada \cite{okada} classifies stationary subgame-perfect equilibria in a three-person random-proposer model. The equilibrium question here concerns fixed parameter vectors in the agencies model \cite{N,later}. This leaves Nash's mixed-equilibrium theorem for finite games untouched. See \cite{survey} for the broader Nash program.

\subhead{Interpretation}
Theorem~\ref{main} does not preclude roots of the first-order equations. It shows that no such root is a mutual best response. Unrestricted history-dependent strategies in a repeated game and the 40-round direct-voting experiment in \cite{experiment} lie outside the theorem.

\newpage
\section{Stationarity and the size of deviations}
\subhead{A saddle on the constant-$q$ surface}
For either contestant, with failure payment $\tau$, take $c=1-q-T$ at an interior stationary point. For the compensated moves in Lemma~\ref{solo}, stationarity implies $G=G_x=G_y=0$ there, so $G_0=G_1=0$. Affinity gives $G_{yy}=0$. Using $G_0=G_1=0$ in the expressions for their derivatives gives
\[
 (2-x)G_1'-(1-x)G_0'=x^2u'/2.
\]
Since $(1-y)G_0'+yG_1'=0$, the left side equals $(2-x-y)G_{xy}$. Differentiating $G=E(1-q-T-c)$ on this surface gives
\[
 T_{yy}=0,\quad T_{xy}=-\frac{x^2 u'}{2E(2-x-y)}<0,\quad
 \det\nabla^2 T=-T_{xy}^2<0 .
\]
Thus stationarity permits both increasing and decreasing directions even when $q$ is held fixed. This argument is conditional on exact stationarity. Small numerical residuals alone cannot certify an exact root.

\subhead{Numerical diagnostics}
Starting from Figures~5 and~6, we solved the 21 archived equations \texttt{ff0} at 80-digit precision and recovered demands by inverting the voting odds. Allowing votes to respond, all 39 own partial derivatives had magnitude below $10^{-60}$ at both reconstructions. Here player~2 changes only the contest after 1 elects 3, using Lemma~\ref{solo} with $x,y$ from player~2's perspective.

\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
Starting data & Target $(x,y)$ & Initial $PP_2$ & Gain in $PP_2$\\
\midrule
Figure 5 & $(.099,.99)$ & $.340821916888$ & $5.48\cdot 10^{-11}$\\
Figure 6 & $(.36,.99)$ & $.363766917530$ & $6.81\cdot 10^{-9}$\\
\bottomrule
\end{tabular}
\end{center}
In Figure~6 the printed $y_{20}$ ($u1b2r31$) is $.36376470$, identical to the adjacent $y_{21}$. The reconstruction gives $.3637688450$ and matches the other twenty entries within $10^{-8}$. This suggests a copying error. All gains here refer to the reconstructed profiles.

For each player and each contest separately we also changed $(x,y)$ to $(x-10^{-7},y+10^{-4})$ at fixed $q$. All 24 tests gave gains, from $3.69\cdot10^{-19}$ to $8.68\cdot10^{-18}$. No offer or demand moved by as much as $2\cdot10^{-8}$.

\subhead{Joint deviations}
We searched all thirteen coordinates per player, first shifting the initial demand and improving contests at fixed $q$, then varying all four elector receipts jointly. Write $b_k$ for the value of the pair omitting player $k$. For Figures 5 and 6, $(b_1,b_2,b_3)$ equals $(0,0,1/3)$ and $(0,0,2/3)$ respectively. The triples $(e_3,e_4,e_5)$ are $(1/200616,1/235464,1/1182264)$ and $(10^{-5},10^{-5},10^{-5})$.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
& Gain for 1 or 2 & Gain for 3 & Largest gain / own payoff\\
\midrule
Figure 5 & $3.132\cdot10^{-9}$ & $2.567\cdot10^{-9}$ & $9.19\cdot10^{-9}$\\
Figure 6 & $3.077\cdot10^{-8}$ & $2.244\cdot10^{-8}$ & $8.46\cdot10^{-8}$\\
\bottomrule
\end{tabular}
\end{center}
The largest gains found are about $6.28\cdot10^{-4}e_3$ and $3.08\cdot10^{-3}e_3$, respectively. Enumerating all 27 opening ballots at 110 digits reproduces the gains shown. The small gains are consistent with accurate approximate equilibria. Certifying an $\varepsilon$-equilibrium would require an upper bound over all deviations.

\newpage
\section{Comparison with the published model}\label{source}
\subhead{The direction of a vote}
Nash's $q_{12}$ means that player 1 elects player 2. The coalition label is therefore $21$, with the representative written first. Set $x=a21f3$, $y=a3f21$, $u=u1b3r21$ and $v=u1b21r3$, using Nash's labels. His formula \cite[p.~552]{N} is
\[
 q_{12}=\frac{(1-x)(1-y)b_3 e_5+2xu+y((2-x)v-xu)}
 {2[1-(1-x)(1-y)(1-e_5)]}.
\]
This is \eqref{val} with $i=3$, $\alpha=u$, $\beta=v$ and $\rho=b_3/2$. The representative's vote depends only on the offer to the representative \cite[pp.~550--551]{N}. The vote of player 1 depends on both $q_{12}$ and $q_{13}$ through their common denominator. A unilateral deviation changes all affected votes.

\subhead{What is assumed}
We use independent ballots, uniform selection among votes cast, and new draws after an empty election. If an empty first election ends the game, all three singletons receive zero. These conventions reproduce the published second-stage formula and the archived first-stage payoff expressions. The range $0\le b_{ij}\le1$ is a hypothesis of Theorem~\ref{main}. The local proof needs only a neighborhood of each current demand. The modified equations with a vote set to zero on p.~558 of \cite{N} concern a different boundary. No finite logit demand attains that vote.

\subhead{Independent checks}
In the symmetric case $b_1=b_2$, we reconstructed the payoffs from all 27 first ballots and four second ballots per contest. After using the archived variable correspondence, clearing denominators gives zero differences for all three components of \texttt{ppvyy} and for the first equation of \texttt{ff0} in \cite{code}. This symbolic comparison checks the source transcription separately from the proof. It does not identify the exact program run for either figure.

\smallskip\noindent{\footnotesize\textbf{Formal verification.} \leanarchive\ Lean~4.37.1 checks Theorems~\ref{main} and~\ref{general} in \texttt{Absence.Original.arbitrarilyClose} and \texttt{Absence.Near.absence}. Within \texttt{Absence}, \texttt{Original.eachContest} proves Lemma~\ref{solo} for all four contests and \texttt{Original.mustBind} handles demand constraints. \texttt{Source.matches\_payoff} and \texttt{Original.directLocal} check the ballot formulation. \texttt{Agencies.crossSign} checks the saddle calculation given the displayed derivative identities. Source interpretation, numerical work and historical claims are outside Lean.\par}
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.\par}

\end{document}